\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array,longtable}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\title{Minimum percolating sets in three-dimensional grids\\of minimum side length three}
\author{}
\date{9 November 2026}
\usepackage{xcolor}\selectcolormodel{gray}\hypersetup{colorlinks=true,allcolors=black,pdfborder={0 0 0},pdfauthor={},plainpages=false,pdfpagelabels,pdfdisplaydoctitle=true}
\begin{document}
\pagenumbering{roman}

\begin{titlepage}
\thispagestyle{empty}\setlength{\parindent}{0pt}
\vspace*{0.045\textheight}
{\sffamily\small PROOFS \& PEOPLE}\par\vspace{1.2em}
{\raggedright\Large\bfseries Minimum percolating sets in three-dimensional grids of minimum side length three\par}

\vspace{1.35em}\hrule height .4pt\vspace{1em}
{\small\textbf{AI-generated working draft.} ChatGPT wrote all of the mathematical text in this draft. The proposed arguments are being shared before independent human verification. The researchers who take this project forward are invited to check the proofs and their novelty, develop and rewrite the work, and become the co-authors of any resulting publication.
This project is offered through \href{https://proofsandpeople.org/}{\underline{Proofs \& People}}.\par}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000019}{\underline{Proofs and People project P000019}} to join the team or volunteer to coordinate it.\par}\medskip

\vspace{1.15em}
{\normalsize\bfseries Project question}\par\smallskip
{\small The draft proposes \(m(a,b,c)=\lceil(ab+ac+bc)/3\rceil\) for ordinary three-neighbour bootstrap percolation whenever a,b,c \(\geq\) 3. This is Conjecture 7.2 of \href{https://arxiv.org/abs/2209.07594}{Extremal bounds for 3-neighbor bootstrap percolation}. It builds on \href{https://www.abelromer.com/static/thesis.pdf}{Romer's thesis} and \href{https://arxiv.org/abs/2509.13589}{Three-neighbour bootstrap percolation in thin three-dimensional grids}. The draft singles out the thickness-three and thickness-four constructions and identifies the remaining attribution question about earlier unpublished work.\par}
\vspace{1em}
{\normalsize\bfseries Where to begin}\par\smallskip
{\small Replay the finite seed certificates, then check the reductions to finitely many strips and shells. Consult the note on Allikvere's unpublished constructions before assigning priority to the thin cases.\par}
\vfill
{\footnotesize\textbf{Research prompt dates.} 8--9 November 2026, Pacific time.\par
Prepared for handover on 9 November 2026.\par}
\end{titlepage}
\pagenumbering{arabic}

\maketitle
\begin{quote}\small
\medskip
\textbf{AI declaration. Prompt dates (Pacific Time): 8--9 November 2026.}
ChatGPT (OpenAI) selected and combined the published constructions cited below,
and generated the proposed additional arrangements, proof text, search programs,
certificate data and verification code. It operated the code for the reported
computational checks. The mathematical constructions implemented in
\texttt{planar.py} and \texttt{notch.py} are from Dukes et al..
This remains a proposed proof until independently verified.
\end{quote}
\begin{abstract}
For the ordinary three-neighbour process on a rectangular grid with side lengths $a,b,c\ge3$,
we propose a computer-assisted proof that the minimum size of a percolating set is
$\lceil(ab+ac+bc)/3\rceil$. The statement is Conjecture~7.2 of Dukes et al..
For thickness three, folded planar constructions reduce two freely varying side lengths to
finite configurations. For thickness four, two explicit constructions allow one octant
to use infections from three neighbouring octants. The finite seed data and a Python
verifier accompany the proof.
\end{abstract}

\section{Statement and lower bound}
Let $(a,b,c)$ denote $P_a\mathbin{\square} P_b\mathbin{\square} P_c$, with nearest-neighbour
adjacency and ordinary boundary conditions. Starting from $A$, repeatedly
infect any vertex having at least three infected neighbours. Write $m(a,b,c)$ for the
minimum size of an initial set that eventually infects the whole box, and put
\[
 S(a,b,c)=ab+ac+bc,\qquad L(a,b,c)=\ceil{S(a,b,c)/3}.
\]
Call a box \emph{optimal} if $m=L$ and \emph{perfect} if $m=S/3$.
Its thickness is its shortest side.
\begin{theorem}\label{main}
For every $a,b,c\ge3$, $m(a,b,c)=L(a,b,c)$.
\end{theorem}
The lower bound is the standard edge-counting argument, as presented in
DNR \cite[Lemma~2.1 and Proposition~2.2]{DNR}.
Order the vertices by infection, putting seeds first.
Each nonseed has at least three earlier neighbours. Counting edges at their
later endpoint gives $3(abc-|A|)\le |E|=3abc-S(a,b,c)$.

Dukes et al. (DNR) proved the formula for thickness at least 11
and posed this statement as Conjecture~7.2 \cite[Theorem~1.6 and
Conjecture~7.2]{DNR}. Romer's thesis contains the earlier development
\cite[Theorem~1.7]{Romer}. Dolphin and Dukes (DD) reduced the threshold to 7
\cite[Theorem~4.3]{DD}. Perfect boxes of thickness at least 5 are already
settled by DNR \cite[Theorem~6.3]{DNR}, with the earlier result in
\cite[Corollary~4.16]{Romer}. DD settle the remaining perfect boxes
of thickness 4 \cite[Theorem~3.5]{DD}.

\subsection*{Sources of the ingredients}
The proof uses the planar constructions and folding strategy of DNR,
including their earlier presentation in Romer's thesis. Romer already
uses a central repeated segment between two end configurations, and also
repeats patterns independently in two coordinate directions
\cite[Chapter~6, especially Constructions~6.4, 6.6--6.8, 6.11 and~6.12]{Romer}.
The additional seed lists and their combinations in this draft are proposed
extensions of this work. The following table identifies the mathematical inputs
and the related earlier methods used in their verification.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.29\textwidth}>{\raggedright\arraybackslash}p{.67\textwidth}@{}}
\toprule
Ingredient in this draft & Source and role\\
\midrule
\endhead
Edge count and infection order &
DNR Lemma~2.1 and Proposition~2.2 \cite{DNR} give the lower-bound
argument. Their discussion identifies it as a standard bound.\\[4pt]
Planar panels with missing corners or a notch &
DNR Lemmas~4.1--4.3, 4.6 and~4.7 \cite{DNR} supply the patterns
implemented in \texttt{planar.py} and \texttt{notch.py}.\\[4pt]
Unfolding three faces and accounting for their size &
Romer Figure~2.1 and Lemma~2.9 \cite{Romer} give this geometric
viewpoint. DNR Section~5 and Lemma~5.2 \cite{DNR} justify transferring
infections through local embeddings.\\[4pt]
Expansion from infected faces &
Romer Lemma~2.4 and Corollaries~2.6--2.8 \cite{Romer}, and DNR
Lemmas~5.1 and~6.1 \cite{DNR}, provide the face-sweeping mechanism
used in the expansion test.\\[4pt]
Octant assembly and the final induction &
Romer Lemma~3.1, Corollary~3.2 and Lemma~3.11 \cite{Romer},
and DNR Lemma~6.1, Corollary~6.2 and Lemma~6.4 \cite{DNR},
give these assembly rules.\\[4pt]
Thin boxes and finite previously settled cases &
DNR Section~5 \cite{DNR} and DD Lemmas~3.1, 3.2, 4.1 and~4.2
and Theorem~3.5 \cite{DD} supply the cases invoked by the verifiers.\\[4pt]
Odd rectangular grids &
Romer Construction~6.3 \cite{Romer} gives the case with a side
congruent to 5 modulo 6. Bushaw--Clifton (BC) Theorem~1.1 records
previously known cases, with attribution, and Theorem~1.5 supplies
the remaining odd-rectangle cases needed here \cite{BC}.\\[4pt]
Directed certificates and information at a separator &
Ackerman--Ben-Zwi--Wolfovitz Lemma~2.1 \cite{ABW} gives the acyclic
formulation of activation. Ben-Zwi--Hermelin--Lokshtanov--Newman
Section~3.1 \cite{BHLN} records boundary activation orders and
residual thresholds, a precedent for the information used at our strip seams.\\
\bottomrule
\end{longtable}
}

The strip-seam and expansion arguments are proved below in the forms used by
the programs. Their placement here supplies verification of the proposed
certificates. The cited papers establish the underlying activation-order,
repetition, folding and assembly methods.

DD report significant unpublished progress by Jaan Allikvere on thicknesses
two and three \cite[Section~5 and reference~1]{DD}. The content of that
private communication is unavailable here. Comparison with it, and the
priority of the proposed extensions, remain questions for the collaboration.

\section{Finite certificates for strips}
\begin{lemma}\label{strips}
The boxes $(3,4,n)$ for $n\ge3$, and $(3,8,n)$ for positive $n\equiv3\pmod6$,
are optimal. So are $(4,h,n)$ for $h\in\{4,5,6,7,9\}$ and $n\ge h$, and $(4,8,9)$.
\end{lemma}
Periodic arrays with finite end configurations appear explicitly in
Romer \cite[Chapter~6]{Romer}, DNR \cite[Propositions~5.8, 5.10 and~5.11]{DNR},
and DD \cite[Appendix~A.2]{DD}. We use such arrays with the following
verification by matching data on two slices. The representation by an acyclic
digraph is the activation-order formulation of Ackerman, Ben-Zwi and Wolfovitz
\cite[Lemma~2.1]{ABW}. The use of an order and remaining threshold information
on a boundary also occurs in \cite[Section~3.1]{BHLN}. The precise matching
condition needed here is checked explicitly.

Encode the seeds on each $a\times b$ slice perpendicular to the last coordinate
by a mask with bit $xb+y$ for position $(x,y)$, indexing from zero. Orient each
grid edge in increasing order of the triple (infection time, within-slice index,
slice index). Infection times are computed in synchronous rounds. Each nonseed
has at least three incoming edges.

Suppose slices $i<j$ in a percolating box have equal masks, the same total
order on their vertices under the natural identification, and matching indicators
for whether each vertex's neighbour in the preceding slice is earlier.
Cut at $i$ and $j$ and insert a second copy of the closed strip $[i,j]$,
identifying corresponding boundary slices. At the new seam each vertex inherits
its within-slice edges and its edge to the right from the piece starting there.
Its incoming-edge indicator on the left agrees with the one in that piece.
Hence each nonseed retains at least three incoming edges.

To prove acyclicity, add all forward comparisons of the total order on each
shared slice. Each individual piece is still acyclic since these comparisons
respect its original ordering. Gluing two such pieces along a totally ordered
slice preserves acyclicity. A directed cycle visiting both pieces would return
to its starting point on the slice by nonempty segments that strictly increase
its order. Adding pieces successively proves the claim for any number of
copies. A topological ordering now gives a valid infection order after the
indicated vertices are seeded.

The operation increases the length by $p=j-i$ and adds the seeds on
slices $i+1,\ldots,j$. We verify their number is $(a+b)p/3$, so every repetition
preserves optimality. For each row of \texttt{strips.json}, the verifier
reconstructs the starting box, checks the two slices and counts the seeds.
The 23 rows give progressions of periods three or six. The verifier also
checks 32 individual boxes. For the remaining precursor lengths it uses DD \cite[Lemma~4.1]{DD},
DNR \cite[Proposition~5.9]{DNR} (also summarized in DD Lemma~4.2),
and DD \cite[Theorem~3.5]{DD} for divisible boxes of thickness four.
These previously known cases are also identified in the program. Beyond the largest starting
length, coverage depends only on the residue modulo six. These checks prove
Lemma~\ref{strips}.

\section{Thickness three}

\subsection{Three folded panels for thickness three}

This construction uses Romer's unfolded representation of three mutually
incident faces and its surface-area accounting
\cite[Figure~2.1 and Lemma~2.9]{Romer}, together with DNR's local-embedding
method \cite[Section~5, Lemma~5.2]{DNR}.
Use coordinates $(i,j,k)$ on $[0,b-1]\times[0,c-1]\times[0,2]$.
Suppose $b=u+s-1$ and $c=v+t-1$, where $s,t\ge2$. In the planar
grid $[0,b+1]\times[0,c+1]$, take the following three disjoint rectangles
(the intervals in this display are half open):
\[
 R_0=[0,u)\times[0,v),\qquad
 R_1=[0,u)\times[v+1,c+2),\qquad
 R_2=[u+1,b+2)\times[0,v).
\]
Their dimensions are $(u,v),(u,t),(s,v)$. Each embeds into the box
by the map
\[
 (i,j)\longmapsto
 \bigl(\min(i,b-1),\min(j,c-1),\max(0,i-b+1,j-c+1)\bigr).
\]
Indeed, the first rectangle lies in the bottom face. Each of the other
two bends through a right angle, taking each planar edge to a grid edge.
The map is injective on each rectangle. It is therefore a local embedding
in the sense of DNR. Their Lemma~5.2 \cite{DNR} shows that each infection
performed internally in a rectangle can also be performed in the box.

For a panel of dimensions $(p,q)$ use the published constructions
of DNR \cite[Section~4]{DNR}. Its initial set has $(pq+p+q-h)/3$ vertices and fills
the panel except for a specified set of $h$ vertices. The two-corner cases use their Lemmas~4.1--4.3 \cite{DNR}.
On the rows starting at $(8,8)$ and $(8,10)$, the first panel uses,
respectively, DNR Lemma~4.6 with $h=9$ and Lemma~4.7 with $h=11$
\cite{DNR}.
Reflections and coordinate permutations preserve these statements. The
three panel costs and the number $k$ of additional infected vertices
satisfy
\[
 \sum_{(p,q,h)}\frac{pq+p+q-h}{3}+k
   =\left\lceil\frac{bc+3b+3c}{3}\right\rceil .
\]
The additional vertices are given in \texttt{three\_panel\_data.json}.
The following finite verification proves that the resulting infection
percolates throughout each infinite family.

The following expansion test uses the face-sweeping argument of Romer's
walls lemma \cite[Lemma~2.4 and Corollaries~2.6--2.8]{Romer} and DNR's
block construction \cite[Lemmas~5.1 and~6.1]{DNR}.
In this test, two neighbours in an unexpanded direction may count separately.
To check a whole family, replace one coordinate position in a bounded
grid by an interval of arbitrary positive length. At a vertex in this
position the verifier counts at most one previously infected neighbour
in that coordinate direction. Several coordinates may be expanded
simultaneously. Suppose this restricted process fills the bounded grid,
and that the fibre of every initially available vertex is fully available
after expansion. Induct along the successful activation order. For each new
vertex choose three witnessing neighbours. If its fibre has positive
extent along a coordinate and one witness uses that coordinate, order
the fibre starting from the side of that witness. For a coordinate in
which no witness is used, choose either order. A linear extension of
the product order infects the whole fibre. In each used direction
the formerly available neighbour either adjoins the fibre, or the next
point in the chosen order has an already infected predecessor inside
the fibre. The other witnessing neighbours are available throughout
their corresponding faces. This proves the claimed expansion rule.

For a two-corner panel certificate cap the lengths $u,v$ individually
at $5$ and use position $2$ as the expandable coordinate in each
capped interval, with positions numbered from zero. For a certificate
using nine or eleven holes, cap the lengths at $13$ and use position $6$.
Lengths below the cap are checked directly. None of the extra seeds or
holes occurs at an expanded position. Thus every marked initial fibre is
available, using the panel construction in the actual box. For fixed
residues the verification requires at most one representative above the
cap, plus the smaller lengths. Substitution in the displayed cost identity
gives the same equality for all longer lengths. Both sides increase by
$2(c+3)$ when $b$ increases by six, and by $2(b+3)$ when $c$ increases
by six. The file \texttt{verify3.py} checks the cost, availability of the
planar lemma, and restricted closure for every required representative.

For each starting pair below the construction applies to
$(b,c)=(B+6i,C+6j)$ for all $i,j\ge0$. Interchanging $b$ and $c$ is permitted.
\[
\begin{array}{ccccc}
(3,3)&(3,5)&(3,7)&(5,5)&(5,7)\\
(5,8)&(5,10)&(7,7)&(3,10)&(5,6)\\
(6,6)&(7,10)&(10,6)&(14,9)&(7,6)\\
(12,3)&(8,6)&(7,8)&(8,10)&(8,8)
\end{array}
\]

Several whole progressions in this table are already known. The rows starting
at $(3,3),(3,5)$ and $(3,7)$ are contained in Romer
\cite[Construction~6.9]{Romer} and DNR \cite[Proposition~5.13]{DNR}.
The table includes them to give uniform verification of the arrangements.
The perfect subfamily $(3,4,n)$ with $n\equiv3\pmod6$ in
Lemma~\ref{strips} is also already established by Romer
\cite[Construction~6.10]{Romer} and DNR \cite[Proposition~5.9]{DNR}.

For example, in the first row $b,c\equiv3\pmod6$. Here $s=t=2$,
so $u=b-1$ and $v=c-1$. The three panels use respectively $bc/3-1$, $b-1$
and $c-1$ seeds. The additional sites are $(0,c-1,0),(b-1,0,0)$
and $(b-1,c-1,2)$. Together the sets have size $bc/3+b+c$.
The verifier specifies which two corners to leave out in each panel.

\subsection{The remaining residue pair}
Suppose $b,c\equiv4\pmod6$ and $b,c\ge10$. Write $b=5+B$, $c=5+C$.
Split the first coordinate as $1+2$. Take internally percolating sets in
the four alternating octants
\[
 (1,5,5),\quad(1,B,C),\quad(2,5,C),\quad(2,B,5).
\]
The last two are perfect by DD \cite[Lemma~3.2(b)]{DD}.
The first two have odd planar sides congruent to $5\pmod6$.
Their optimality is given directly by Romer \cite[Construction~6.3]{Romer}.
This is also among the previously known cases recorded, with attribution
to DNR, in BC \cite[Theorem~1.1]{BC}. For each of those two boxes the number of
seeds is $(S+1)/3$. We assemble them with Romer's Corollary~3.2 \cite{Romer},
equivalently DNR Corollary~6.2 \cite{DNR}.
The four $S$ values sum to $S(3,b,c)$, because
each pair of coordinate intervals occurs exactly once in the four chosen octants.
Once those octants have filled, each remaining octant has full neighbours
on three perpendicular faces and fills in order of distance from their common
corner. The accumulated rounding gives $(S(3,b,c)+2)/3=L(3,b,c)$.

The table covers the other 20 unordered pairs of residues. Taking account of
the starting lengths, and using DNR Corollaries~5.12 and~5.14 when a side
equals $6$ or $3$ \cite[Corollaries~5.12 and~5.14]{DNR}, the remaining boxes up to permutation have $b=4$, or have
$b=8$ and $c\equiv3\pmod6$. To check this finite residue comparison, replace
each coordinate larger than $20$ by its unique representative in $[15,20]$.
All the tabulated lower cutoffs are at most $14$, and the congruence
conditions have period six. Lemma~\ref{strips} covers both remaining
families. This proves the theorem at thickness three.

\section{Thickness four}
We use a boundary-assisted variant of the four-box construction of
Romer \cite[Corollary~3.2]{Romer} and DNR \cite[Corollary~6.2]{DNR}.
The step filling a box from three incident infected faces is already
Romer Corollary~2.7 \cite{Romer}, and is a special case of DNR
Lemma~5.1 \cite{DNR}. The variant below permits a designated corner piece
to use infections supplied by its neighbours. Partition each coordinate interval into two nonempty intervals. Call the resulting eight boxes $Q_{uvw}$, with $u,v,w\in\{0,1\}$, where a zero indicates the first interval. Write $(r,s,t)$ for the dimensions of $Q_{000}$. Use coordinates starting at zero and let
\[
\begin{aligned}D&=\{0,\ldots,r\}\times\{0,\ldots,s\}\times\{0,\ldots,t\},\\
H&=\{(x,y,z)\in D:\text{ at least two of }x=r,\ y=s,\ z=t\text{ hold}\}.\end{aligned}
\]
Suppose $P\subseteq D\setminus H$ has the property that $P\cup H$ percolates in $D$. Place $P$ together with internally percolating sets in $Q_{011},Q_{101},Q_{110}$. Once these three boxes have filled, every point of $H$ except $(r,s,t)$ is infected. The three immediate predecessors of $(r,s,t)$ then infect it. Thus $D$, and in particular $Q_{000}$, fills. Each remaining box has three full incident faces in neighbouring boxes. Starting at their common corner, infection proceeds in order of increasing distance from that corner. This proves that these four sets percolate together. A reflection gives the same conclusion with any one of the four even-parity boxes in the role of $Q_{000}$.

The sums $S$ of the four even-parity boxes add to $S$ of the whole box. Indeed, each of the four combinations of first and second coordinate intervals occurs exactly once among these boxes, and likewise for the other two pairs of coordinates. Consequently, if three terms are integers after division by three, one can round up the fourth without any extra loss.

For thickness four we need two relative constructions. Number vertices of $D$ by $((s+1)x+y)(t+1)+z$. The following table specifies $P$.
\[
\begin{array}{c|l}
(r,s,t)&\text{indices of }P\\\hline
(1,3,6)&1,7,9,11,17,19,28,30,32\\
(1,6,6)&1,7,9,11,17,26,32,40,49,51,53,63,67,71,77,79.
\end{array}
\]
The sets have sizes $S(1,3,6)/3=9$ and $S(1,6,6)/3=16$, respectively. For an explicit verification, start at $A_0=P\cup H$ and adjoin in each round every vertex with at least three neighbours in the previous set. The successive cardinalities, including the initial and final sets, are
\[
\begin{array}{c|l}
(1,3,6)&20,29,31,34,36,40,44,48,52,55,56\\
(1,6,6)&30,44,48,52,55,60,66,71,75,79,82,86,91,95,97,98.
\end{array}
\]
In the remaining case $(1,3,3)$ use the four corners and the centre
of the $3\times3$ square. This is the smallest nontrivial example of the
Mersenne-square construction discussed in DNR \cite[Figure~1]{DNR},
where it is credited to Benevides, Bermond, Lesfari and Nisse \cite{BBLN};
see also Romer \cite[Construction~5.7]{Romer}.

Let $5\leq u,v$ be odd. If $3\nmid uv+u+v$, the $u\times v$ rectangle has a three-neighbour percolating set of size $\lceil(uv+u+v)/3\rceil$. If either side is $5\pmod6$, Romer Construction~6.3 \cite{Romer}
applies directly. The other cases follow from BC \cite[Theorem~1.5]{BC}.
For comparison, BC Theorem~1.1 records the previously known
case with a side congruent to 2 modulo 3, explicitly attributing it to DNR.
BC's parity-adjusted lower bound for two odd sides is precisely the displayed ceiling.
The only possible exceptions in BC's theorem for odd $u,v\geq7$ have $u\equiv v\equiv 1\pmod6$ or $u\equiv v\equiv3\pmod6$. In the first case $uv+u+v\equiv1+1+1=0\pmod3$, and in the second all three terms vanish modulo three.

We prove the thickness-four statement for all $b,c\in\{8,10,11,12,\ldots\}$. Divisibility cases follow directly from DD \cite[Theorem~3.5]{DD}, so suppose $3\nmid S(4,b,c)$. Set
\[
 i=\begin{cases}3& b\text{ even},\\6& b\text{ odd},\end{cases}
 \quad
 j=\begin{cases}3& c\text{ even},\\6& c\text{ odd},\end{cases}
 \qquad B=b-i,\quad C=c-j.
\]
Then $B,C$ are odd and at least five. Split the three dimensions as $1+3$, $i+B$, $j+C$. The four selected boxes have dimensions
\[
 (1,i,j),\qquad (1,B,C),\qquad (3,i,C),\qquad (3,B,j).
\]
The last two are perfect by Corollaries~5.12 and~5.14 of Dukes et al., since $i,j\in\{3,6\}$ and $B,C\geq5$ \cite[Corollaries~5.12 and~5.14]{DNR}. For $(1,i,j)$ use the relative constructions above, transposing the last two coordinates if needed. These first, third and fourth $S$ terms are multiples of three. Therefore $S(1,B,C)=BC+B+C$ is nonzero modulo three, and the odd-rectangle result applies. The four-box construction now gives an optimal set in $(4,b,c)$.

The side lengths at least four omitted by this argument are $4,5,6,7,9$. Lemma~\ref{strips} covers each omitted side $h$ when the other side is at least
$h$. If the other side is smaller and is not itself in the omitted list, the
only possibility is $(b,c)=(8,9)$ up to permutation. This case is also in
Lemma~\ref{strips}. This completes thickness four.

\section{Thickness five and higher}
Assume $5\le b\le c$ and consider $(5,b,c)$. The divisible cases
are already settled by Romer \cite[Corollary~4.16]{Romer} and DNR
\cite[Theorem~6.3]{DNR}. The cases $c\le7$ follow from DD
\cite[Lemma~4.1]{DD}. We use the four-box assembly from
\cite[Corollary~3.2]{Romer} and \cite[Corollary~6.2]{DNR}.
Suppose $c\ge8$ and $3\nmid S(5,b,c)$. Choose the unique
$s,t\in\{2,3,4,5,6,7\}$ such that
\[
 u=b-s\equiv3\pmod6,\qquad v=c-t\equiv0\pmod6 .
\]
Here $u\ge3$ and $v\ge6$. Split the dimensions as $2+3,s+u,t+v$.
The four alternating octants are
\[
 (2,s,t),\qquad (2,u,v),\qquad (3,s,v),\qquad (3,u,t).
\]
The second is perfect by DNR \cite[Propositions~5.3 and~5.7]{DNR},
as summarized in DD \cite[Lemma~3.1]{DD}, since $u,v$ are multiples of
three of opposite parity. The third is perfect by the thickness-three result
when $s\ge3$, and by DD \cite[Lemma~3.2(a)]{DD} when $s=2$.
The fourth is likewise perfect when $t\ge3$, and also when $t=2$ and $u\ge6$
by DD \cite[Lemma~3.2(a)]{DD}. The sole exception is $(u,t)=(3,2)$.
In this case $c\equiv2\pmod6$. If $c\ge14$, replace $t$ by $8$ and $v$
by $c-8$. Now $(3,u,t)=(3,3,8)$ is perfect, $v\ge6$, and the other two
perfect octants remain covered. We treat $c=8$ separately below.

In every required case $(2,s,t)$ is optimal. For $s,t\le7$ with one of
them in $\{4,5\}$ this follows from DD \cite[Lemma~4.1]{DD}, and for
$\{s,t\}=\{3,6\}$ or $s=t=6$ it follows from DD \cite[Lemma~3.2(a)]{DD}.
The case $(s,t)=(3,3)$ would make $b,c$ multiples of three and has already
been treated. After the change to $t=8$, the possibility $s=2$ would imply
$b=5$ and $c\equiv2\pmod6$, again a divisible case. The remaining
unordered pairs have direct finite seed lists in \texttt{small\_boxes.json}
(with permutations of coordinates allowed):
\[
\begin{gathered}
 (2,2),\ (2,3),\ (2,6),\ (2,7),\ (3,7),\ (6,7),\ (7,7),\\
 (3,8),\ (4,8),\ (5,8),\ (6,8),\ (7,8).
\end{gathered}
\]
Together the three perfect octants and one optimal octant meet $L(5,b,c)$.

It remains to handle $c=8$ and $(u,t)=(3,2)$ before the adjustment.
Here $5\le b\le8$, and $b=5,8$ give divisible cases. For $(5,6,8)$,
the splits $2+3$, $3+3$, $4+4$ use two copies each of $(2,3,4)$ and
$(3,3,4)$, of sizes $9$ and $11$. Their sum $40$ equals $L(5,6,8)$.
For $(5,7,8)$ the finite certificate has 44 seeds and fills the grid in 30
synchronous rounds.

Finally, apply the existing enlargement lemma of Romer
\cite[Lemma~3.11]{Romer} and DNR \cite[Lemma~6.4]{DNR}.
For completeness, whenever all three sides are at least six,
split each as $3+(a_i-3)$.
Use alternating octants so that one has dimensions $(a-3,b-3,c-3)$.
The other three each have two sides of length three and a third side of length
at least three. Those three boxes are perfect by DNR \cite[Corollary~5.14]{DNR}.
The operation thus preserves optimality. Inducting on the shortest side,
starting at $3,4,5$, proves Theorem~\ref{main} for all larger boxes as well.

\section*{Reproducing the proof}
Extract the accompanying source and certificate archive and run
\texttt{python3 verify.py} with Python 3.10 or later, using ordinary
assertion-enabled execution. No search program or third-party package is
required. The verifier checks all twenty two-parameter families, strip
seams and precursor lengths, the two relative constructions, and the
thirteen finite boxes for thickness five. An additional check constructs the actual
seed sets and runs ordinary bootstrap percolation on 320 uncompressed boxes,
starting at the tabulated minima. The implementations in \texttt{planar.py}
and \texttt{notch.py} reproduce DNR Lemmas~4.1--4.3, 4.6 and~4.7
\cite{DNR}, with the indicated reflections and transpositions.
These published patterns are inputs to the proposed constructions.
The input records and code specify the additional seeds and all coordinate
conventions. The file \texttt{SOURCES.md} gives the source and purpose of
each borrowed ingredient and identifies previously settled cases among the
certificates.

\normalsize
\section*{Sources and proof ingredients}
\href{https://arxiv.org/abs/2209.07594}{Extremal bounds for three-neighbour bootstrap percolation in dimensions two and three} is the source of Conjecture 7.2, the planar patterns and the three-dimensional assembly rules. \href{https://www.abelromer.com/static/thesis.pdf}{Abel Romer's thesis} gives an earlier account of those constructions. The source-by-source table in this packet identifies the lemmas and where the programs implement them.
\par\medskip
\href{https://arxiv.org/abs/2509.13589v3}{Dolphin and Dukes, version 3} already proved the full rounded formula for minimum side at least seven and the integral case for minimum side at least four. Their Section 5 reports unpublished progress by Jaan Allikvere on thicknesses two and three. Overlap with that work remains unresolved. \href{https://arxiv.org/abs/2608.06133}{Bushaw and Clifton} supply later planar results used for comparison.

\end{document}